\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1in,vmargin=0.96in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{173442}
\definecolor{accent}{HTML}{075F60}
\usepackage[colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent]{hyperref}
\hypersetup{pdftitle={The maximum volume of maximal hollow lattice polytopes},pdfauthor={Michael Reale}}
\newcommand{\Z}{\mathbb Z}\newcommand{\R}{\mathbb R}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\lw}{\operatorname{lw}}\newcommand{\intr}{\operatorname{int}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} The maximum volume of maximal\\[4pt] hollow lattice polytopes\par}
\vspace{13pt}
{\large Michael Reale, Ph.D.}\\[3pt]
{\small Graviterra, California, USA}\\[3pt]
{\small Corresponding author \quad\href{mailto:mreale@graviterra.org}{\texttt{mreale@graviterra.org}}\qquad
\href{https://orcid.org/0009-0003-7377-4541}{ORCID 0009-0003-7377-4541}}
\end{center}

\begin{abstract}
A hollow lattice polytope has no lattice point in its interior. Such polytopes have unbounded volume in every dimension greater than one, yet only finitely many are maximal under inclusion up to affine lattice equivalence. We determine the largest volume in this finite class and characterize equality, resolving a conjecture of Averkov. In dimension $d\ge1$ the maximum normalized volume is $(s_d-1)^2$, where $s_1=2$ and $s_{i+1}=1+s_1\cdots s_i$. The unique maximizer up to affine lattice equivalence is the coordinate simplex with intercepts $s_1,\ldots,s_{d-1},s_d-1$. The same sharp bound holds for hollow lattice polytopes admitting no hollow lattice projection of codimension one. We first force a projection of small normalized volume. The fibre over an interior lattice point of this image is itself hollow, so an induction requiring an interior lattice point in the fibre cannot proceed. Instead we increase the rank of the projection while controlling affine first moments at a chosen lattice point. Equality in the final one-dimensional fibre determines the simplex. We formalize the main theorem in Lean.
\end{abstract}

\section{The sharp bound}
For $d\ge2$ the boxes $[0,N]^{d-1}\times[0,1]$ have arbitrarily large volume as the integer $N$ increases. They have no interior lattice points. Each can be enlarged without losing this property. What is the largest possible volume when no enlargement to another hollow lattice polytope is possible?

A body is a compact convex set with nonempty interior. It is \emph{hollow} if its interior misses the lattice. We take the lattice to be $\Z^d$. A lattice polytope is the convex hull of finitely many lattice points. A lattice projection in lattice coordinates is a real linear map taking $\Z^d$ onto $\Z^j$. A rank-$j$ image $Q$ has ordinary volume $|Q|$ in lattice units and normalized volume $j!|Q|$. Put $f_0=1$ and $f_{i+1}=f_i(f_i+1)$.

\begin{theorem}[Averkov's Conjecture~8 \cite{averkov}]\label{sharp}
Let $d\ge1$. Among hollow lattice polytopes of dimension $d$ maximal by inclusion among hollow lattice polytopes, the unique volume maximizer up to affine automorphisms of $\Z^d$ is
\[
 S_{d,0}=\conv\{0,(f_0+1)\mathbf{e}_1,\ldots,(f_{d-2}+1)\mathbf{e}_{d-1}, f_{d-1}\mathbf{e}_d\}.
\]
Its normalized volume is $f_{d-1}^2$. In dimension one this means the unit interval.
\end{theorem}

Write $s_i=f_{i-1}+1$ for $i\ge1$. Thus $s_1,s_2,\dots=2,3,7,43,\dots$ are the Sylvester numbers. The identity
$\sum_{i<d}1/s_i+1/f_{d-1}=1$ follows by telescoping. The simplex is hollow and the all-ones vector lies in the relative interior of its sloping facet. Replacing a single entry by zero gives an integral relative interior point on each coordinate facet. A convex enlargement past a facet makes that point interior, so the simplex is maximal. Its normalized volume is the product of its intercepts, namely $f_{d-1}^2$. The first four normalized maxima are $1,4,36,1764$. This proves attainment, and dimension one follows immediately. We first treat the following necessary condition for all larger dimensions.

\begin{theorem}\label{main}
Let $P$ be a full-dimensional hollow lattice polytope of dimension $d\ge2$. If $d!|P|\ge f_{d-1}^2$, there is a proper lattice projection of positive rank $j$ with
\[
 j!|\pi P|\le f_j .
\]
If $P$ is inclusion-maximal among hollow lattice polytopes, every such image contains an interior lattice point.
\end{theorem}
The first thresholds are $2,6,42,1806$. Equality at a projected threshold is essential. The simplex in Averkov's Conjecture~8 \cite{averkov}, with intercepts $f_0+1,\ldots,f_{d-2}+1,f_{d-1}$, projects to an interval of length two on its first axis. Already in dimension two, the triangle with intercepts two has normalized area four, and every primitive width is twice a positive integer. Thus a strict projected inequality would be false.

\section{Reduction to real bodies}
The lattice width is the infimum of the widths in primitive integral linear forms. Such forms are precisely the integral forms mapping the lattice onto $\Z$. They pull back to primitive forms under lattice projections, and each extends to a unimodular system of rows. In particular, a width bound on all planar images implies the same bound on the original body. In dimension $d\ge3$ we prove the following real-body version.
\begin{theorem}\label{real}
Let $P$ be a hollow body of dimension $d\ge3$ and lattice width at least three. Suppose every proper rank-two image has area at least $7/2$, every proper rank-three image has volume at least $43/6$, and each rank $4\le i<d$ image $Q$ satisfies $i!|Q|>f_i$. Then
\[
 d!|P|<f_{d-1}^2 .
\]
\end{theorem}
If a lattice polytope has no small projection, these hypotheses follow by integrality. For completeness, choose generic heights on a finite generating set. For each affinely dependent subset a single nonzero affine relation excludes a proper hyperplane of heights, so every affine contact set is independent. The upper faces of the lifted hull project to simplices. They cover the interior of the polytope. Indeed, separate a highest lift from the interior of the downward closure of the lifted hull. The separating functional has a positive vertical coefficient because a point below the minimum lifted height over an interior base point is interior to the downward closure. A convex combination with equality in the resulting affine upper bound uses only contact points. Two different contact simplices have disjoint interiors, since their supporting affine maps would otherwise agree on an open set. The boundaries are null. Lower-dimensional cells have zero ambient volume, and each full-dimensional simplex has normalized volume equal to an absolute integer determinant. This proves integrality for every lattice image. The rank-one assertion follows directly from integral endpoints.

Following the argument of Nill and Ziegler \cite[Corollary~1.3]{nz}, for maximal $P$ suppose a proper image is hollow. The projection kernel contains a nonzero lattice vector $\mathbf{z}$, and adding $[0,\mathbf{z}]$ to $P$ gives a strictly larger lattice polytope with the same image. Interior points map to interior points, so the larger polytope remains hollow. This contradicts lattice maximality. The wide planar obstruction below handles dimension two.

\paragraph{Prior work and proof strategy.}
The intercepts come from the construction in Averkov, Wagner and Weismantel \cite[Remark~3.10]{aww} at unit spacing. We include the origin, as in Averkov \cite[p.~2]{averkov}. Averkov \cite[Section~4]{averkov} records the known cases in dimensions two and three. His Theorem~3 treats simplices with a facet having exactly one lattice point in its relative interior. Our competitors need not be simplices. Maximality here is among lattice polytopes. Maximality among all hollow convex bodies is a stronger requirement in dimension at least four \cite[Theorem~1.4]{nz}.

Our starting point is the projection method of F.~Liu, J.~Tang, S.~Tao and Z.~Zhang, \href{https://tygerliu.github.io/pub/ZPW-Volume-Conjecture.pdf}{\emph{Proof of the Zaks--Perles--Wills volume conjecture}} (manuscript dated 20 November 2026, denoted LTTZ below). Their Theorems~1.2 and~2.1 and Proposition~2.2 assume a positive number of interior lattice points. Their induction uses a fibre containing at least one interior lattice point. Over an interior lattice point of a proper image of a hollow polytope, every fibre is hollow in its fibre lattice. This is precisely where the positive-count argument stops.

Sections~3--6 adapt the estimates in LTTZ, Sections~2--6, to force a small projection. Their proof of Proposition~5.5 already gives the bound $71$ for a hollow translate at scale $0.99$. Our treatment of the middle range in dimension four keeps a finite integral and avoids their planar case split and the second moment in their equation~(5.3). Section~7 uses a different induction. An interior lattice mark on a projection comes with a bound on affine integrals. When the remaining fibre has dimension at least two we construct a mark at higher rank, with a strict moment bound even when the projected volume becomes too large to use again. Section~8 follows equality back from the last interval to the original polytope.

\section{Longest chords}

We use the longest-chord estimates of LTTZ, Lemmas~3.1--3.3. For a convex body $K\subset\R^i$ set
\[
L=L(K)=\max\{r\ge0:r\mathbf{v}\in K-K,\ \mathbf{v}\in\Z^i\text{ primitive}\}.
\]
The endpoints of the chord may be arbitrary real points. Any positive candidate $r_0$ restricts competing directions to the finite set of lattice vectors in $(K-K)/r_0$, so compactness gives a maximum. Complete a maximizing direction to a lattice basis and make it vertical. Write $D_t$ for the bases of vertical chords of length at least $t$, with $D_0$ the entire projection. These are compact convex sets, since they are projections of intersections of translates. Their interpolation follows from convexity and the interpolation of intervals.

For a body of dimension $n+1$ with $n\ge1$, the function $t\mapsto |D_t|^{1/n}$ is nonincreasing and concave on $[0,L]$ by Brunn--Minkowski. Fubini gives $|K|=\int_0^L |D_t|\,\mathrm{d}t\le L|D_0|$. If $L>1$, then $D_1$ contains a translate of $(1-1/L)D_0$. It is hollow if $K$ is hollow. Indeed at an interior point of $D_1$ the chord length is strictly greater than one, by extension away from a maximizing point and concavity of the length. Equivalently, give a longest chord weight $1/L$ and an interior point weight $1-1/L$ to get a closed unit chord in the interior. Extend from that base past the desired base within $D_1$ and mix once more. An integral base would therefore produce an interior lattice point in $K$.

For $L>1$, normalize the root of the cap volume to one at $t=1$. Its upper supporting line has form $1+c(1-t)$, with $0\le c\le1/(L-1)$ by monotonicity and nonnegativity at $L$. This gives
\[
 |D_0|\le |D_1|(1+c)^n,\qquad
 |K|\le |D_1|\int_0^L (1+c(1-t))^n\,\mathrm{d}t. \tag{1}
\]
For $c>0$ extending the integral to the zero of the line gives the bound $(1+c)^{n+1}/((n+1)c)$ on the integral. Alternatively the finite integral is convex in $c$ since the integrand is a power of a nonnegative affine function of $c$. Its maximum over the full slope interval is bounded by its endpoint maximum
\[
 \max\{L,\ L^{n+1}/((n+1)(L-1)^n)\}. \tag{2}
\]

Write $L(S)$ for the longest lattice chord length of $S$. The projection satisfies $L(D_0)\le2L$ and, if $L>1$, $L(D_1)\le\max(L,2L-2)$. To check this, take a difference $(b\mathbf{v},a)\in K-K$ over a primitive $\mathbf{v}$ with $b>L$. For any integer $m$, one has $|a-bm|\ge b-L$. Otherwise at $s=L/b$ we have $s|a-bm|<(1-s)L$, and the strict inequality persists just above $s$. By mixing the difference with an element of the vertical interval $[-L,L]$ in $K-K$, we obtain a difference $sb(\mathbf{v},m)$ longer than $L$. Thus all possible $a$ avoid open intervals of radius $b-L$ about $b\mathbb Z$. For $b>2L$ these intervals cover the line. Otherwise each gap has length $2L-b$, proving the first bound. For bases in $D_1$ the possible differences include an interval of length at least two, proving the second.

In dimension $i$, $|K|\le L^i$ because the interior scaled by $1/L$ is injective modulo the lattice. Indeed two congruent points would give a chord that could be extended past $L$. Splitting into unit cells and translating into the unit cube preserves measure. If $K$ is hollow and $T\ge\max\{L,2\}$, then
\[
 2|K|\le T^i. \tag{3}
\]
For any $\mathbf{p}\in\operatorname{int}K$ use the translate
\[
 A=(\operatorname{int}K)/T+(1/2-1/T)\mathbf{p} .
\]
If the torus images of $A$ and $-A$ met, two points of $A$ would sum to a lattice point. Their sum lies in $\operatorname{int}K$ by convexity, a contradiction. Both have measure $|K|/T^i$.

\textbf{Planar estimate.} For clarity, we prove the bound needed from Averkov and Wagner \cite{aw} directly. See also LTTZ, Lemma~3.5. Suppose a hollow planar body $K$ has lattice width at least $\rho$ where $1<\rho\le2$. Then
\[
 |K|\le\Phi(\rho):=\frac{\rho^2}{2(\rho-1)}.
\]
Indeed $\Phi(\rho)-2=(2-\rho)^2/(2(\rho-1))\ge0$, so if $L\le2$, use (3) with $T=2$. For $L>2$, write $w=|D_0|$ in split coordinates along the longest primitive chord. This is a width in a primitive lattice direction, so $w\ge\rho$. Since $D_1$ is a hollow interval, $|D_1|\le1$ (an open interval of length greater than one contains the integer immediately above its left endpoint). As $D_1$ contains a translate of $(1-1/L)D_0$, we have $w\le L/(L-1)<2$.

For details of the integral step, put $q(t)=|D_t|$. The upper support at 1 in (1) gives $q(t)\le q(1)(1+c(1-t))\le 1+c(1-t)$ and $0<w-1\le c\le1/(L-1)<1$. Integrating this line all the way to its zero therefore gives
\[
 |K|\le\frac{(1+c)^2}{2c}=\Phi(1+c)\le \Phi(w)\le\Phi(\rho).
\]
Here $\Phi$ decreases on $(1,2]$ by differentiation. The planar formalization allows an even more general affine support by clipping it at $w$. Explicitly, for any $c\ge w-1$, integrate $\min(w,1+c-ct)$ from zero to $1+1/c$, using the changeover at $1-(w-1)/c$. The result is $w+w(2-w)/(2c)\le\Phi(w)$. Both arguments use only the elementary interval form of the chord-level concavity.

\paragraph{Lattice polygons.}
For a hollow lattice polygon, suppose every primitive width exceeds two. Each is integral. Split along a longest lattice chord and let $w\ge3$ be the horizontal width. Then $w\le2L$, hence $L>1$. Also $(1-1/L)w\le1$, since $D_1$ is a hollow interval. These force $w=3$, $L=3/2$. A pair of lattice vertices realizing $w$ has integral vertical difference $\tau$. The gap estimate gives $|\tau-3m|\ge3/2$ for every integer $m$, impossible modulo three. This proves Theorem~\ref{main} for $d=2$.

\section{Three dimensions}

Let $0.6<s\le1$. Suppose $K$ is a hollow three-dimensional body of width at least $3s$ whose planar lattice images all have area at least $(7/2)s^2$. We use exact rational decimals throughout. Put
\[
 k=L(K),\quad A=81/40,\quad \gamma=21/16,\quad q=s/(s-0.6).
\]
We obtain the two estimates
\[
 |K|\le \max\{729/128,Aq, Ak\}, \tag{4}
\]
and, when $\gamma s>1$,
\[
 |K|\le H(s):=\max\{729/128,Aq,A(\gamma s)^3/(3(\gamma s-1))\}. \tag{5}
\]
These inequalities follow the rank-three argument of LTTZ, Lemma~5.1. Here are the details.

For $k\le9/4$ use (3) with $T=9/4$. For $k\ge9/4$, the projected chord set $D_1$ is hollow with width at least $v=w(1-1/k)>1$ where $w=3s$. For $9/4\le k\le q$, $v\le9/5$. Equations (1) and (2) give
\[
 |K|\le\max\left\{\frac{w^2(k-1)^2}{2((w-1)k-w)},\frac{w^2k^2}{6((w-1)k-w)}\right\}.
\]
Both are convex in $k$ by division of a squared affine function by a positive affine one. At $9/4$ the second is larger and equals $Aq\, w/3\le Aq$. At $q\ge5/2$ the first is larger and equals $Aq$.

For $k\ge q$, $|D_1|\le\Phi(9/5)=A$, so (2) gives $|K|\le Ak$. Since $|D_0|\ge (7/2)s^2\ge A(\gamma s)^2$, the slope in (1) satisfies
\[
 \gamma s-1\le c\le 1/(k-1)\le2/3.
\]
For $\gamma s>1$ extend (1) to the zero of the line. The function $(1+c)^3/(3c)$ is convex on $c>0$ by expansion. At $c=2/3$ the bound including the factor $A$ is $75/16<729/128$. At $c=\gamma s-1$ it is the third term of (5). In particular $H$ is convex on its domain by expansion of the third term as a scaled sum of quadratic, linear, constant and positive reciprocal terms.

\section{Four dimensions without the planar-fibre dichotomy}

Let $W$ be a hollow four-body containing a translate of $0.99Q$ for a four-dimensional convex body $Q$ where all planar projections of $Q$ have width at least three and area at least $7/2$ and every rank-three projection has volume at least $43/6$. Then
\[
 |W|<71. \tag{6}
\]
Compare LTTZ, Lemma~5.4(i) and the proof of Proposition~5.5. There the bound $71$ is obtained on the contracted hollow copy. Here $V=W/0.99$ contains a translate of $Q$ and its required hollow copy is $W$ itself. The strict covering radius hypothesis in that proposition is used to obtain a hollow translate. We already have the translate and derive the estimate directly.

Write $J=L(W)$. If $J\le3.4$, use (3) with $T=3.4$ to get $|W|\le3.4^4/2<71$. Otherwise let $K=D_1(W)$ in a longest direction and $k=L(K)$. Equations (1)--(2) give $|W|\le J|K|$, since $4(1-1/J)^3>1$. Also $k\le 2J-2$ and $K$ is hollow and contains a translate of a rank-three image of $Q$ scaled by
\[
 s=0.99(1-1/J)>0.6 .
\]
For $3.4\le J\le5.5$, the terms $729J/128$ and $AJq$ are below 71. Indeed $Jq=0.99J(J-1)/(0.39J-0.99)$ is convex there by division, and both endpoint values after multiplication by $A$ are below 51. When $J\le4.7$ the remaining bound from (4) is $2AJ(J-1)\le70.4295<71$.

\textbf{The interval $4.7\le J\le5.5$.} It remains to treat $k\ge q$. Here $q>3$ and $1<\gamma s$. Retain the \emph{finite} integration interval in (1) for $K$. Thus
\[
 |W|\le JA\,F(k,c),\qquad
 F(k,c)=\int_0^k(1+c(1-t))^2\,\mathrm{d}t
 =k[1+(2-k)c+(1-k+k^2/3)c^2].
\]
For fixed $k\ge3$, $F$ decreases in $c$ on $[0,1/(k-1)]$. Its derivative in $c$ increases, and at $1/(k-1)$ it is $k^2(1-k/3)/(k-1)\le0$. For fixed $c$ it increases in $k$ by the nonnegative integrand. Thus on each interval $a\le J\le b$ below we use $c\ge c_a:=\gamma\cdot0.99(1-1/a)-1>0$, then $k\le2b-2$. First decrease the slope at fixed $k$, then increase the integration endpoint. The squared integrand is nonnegative even beyond the zero of the line. This second step only compares integrals of polynomials. Direct rational substitution gives the bounds in Table~\ref{tab:four}.

\begin{table}[!htbp]
\centering\small
\caption{Bounds for the volume of $W$ in the three ranges $a\le J\le b$}\label{tab:four}
\vspace{3pt}
\begin{tabular}{ccc}\toprule
$a$ & $b$ & Upper bound on $b A F(2b-2,c_a)$ \\\midrule
4.7 & 5 & 70.48 \\
5 & 5.3 & 70.70 \\
5.3 & 5.5 & 70 \\
\bottomrule\end{tabular}
\end{table}

In this way even the weakest permitted planar image area suffices over the entire interval.

\textbf{The interval $5.5\le J\le11$.} Here $0.81\le s\le0.9$. Use (5). It suffices to have $H(s)<71(1-s/0.99)$. By convexity check the two endpoints. Direct substitution gives $H(0.81)<12.9<142/11$ and $H(0.9)<6.25<71/11$.

\textbf{The remaining case $J\ge11$.} Use (5) at $0.9$ for $K$ by inclusion of the smaller homothet. Thus $|K|<25/4$. The slope $b$ for $W$ in (1) has $b\le1/(J-1)\le1/10$. Since $(25/4)(1+b)^3\ge0.99^3 (43/6)$ it also satisfies $b>1/30$. Extending the supporting line integral in (1) to its zero gives
\[
 |W|\le (25/4)(1+b)^4/(4b)\le (25/4)(11/10)^4(30/4)<71.
\]
This proves (6).

\section{Descent through higher ranks}
We prove Theorem~\ref{real}. In dimension three use (5) at one, which gives $H(1)<6$. In dimension four use (6) with $W=Q=P$, since a body contains a translate of its contraction. This gives $|P|<71<42^2/24$.

We follow the successive projections in LTTZ, Lemma~6.1 and Section~6.2, with constants for the hollow case. Now let $d\ge5$. Suppose for a contradiction that $d!|P|\ge f_{d-1}^2$. Set $Q_d=P$ and successively project along a longest primitive chord of $Q_i$ to get $Q_{i-1}$. Write $Y_i=|Q_i|$, $J_i=L(Q_i)$, and $Y=Y_4$. The inequalities above give
\[
 Y_i\le J_i^i,\qquad Y_i\le J_iY_{i-1},\qquad J_{i-1}\le2J_i .
\]
If a translate of $tQ_i$ is hollow and $tJ_i>1$, then its unit chord set contains a hollow translate of $(t-1/J_i)Q_{i-1}$. A further contraction about any point of this copy preserves hollowness. We may therefore pass down the flag, losing at most $1/J_i$ in scale per step, as long as the new scale is positive. By composition of projections $Y_3\ge43/6$ and $Y>1806/24>75$.

For a hollow translate of $s Q_3$, $0.6<s\le1$, put $A=81/40$ and $g=21/16$. By (4) and (5) above, dividing the two bounds by $s^3$ and using $J_3\le2J_4$, one obtains
\[
 Y_3\le\max\left\{\frac{729}{128s^3},
 \frac{A}{s^2(s-0.6)},\frac{2A J_4}{s^2}\right\}.
 \tag{7}
\]
When $gs>1$ one may replace the last term by
\[
 \frac{Ag^3}{3(gs-1)}.\tag{8}
\]
In particular, at $s=0.93$ the maximum with (8) is below $7.1<43/6$. Thus $0.93 Q_3$ admits no hollow translate. The four-dimensional input, used once, is that a hollow translate of $0.99Q_4$ has volume less than 71, by (6).

\subsection{Initial contraction}

Set $A_i=f_{i-1}^2/i!$ for $i\ge5$. We have $Y_i\ge A_i$ both at the top by contradiction and below by the proper projection inequalities. Thus $J_i\ge A_i^{1/i}$. Direct evaluation gives
\[
 A_5>27000>7.5^5,\qquad A_6>14\cdot10^9>48^6,\qquad A_7>1500^7.
\]
For $i\ge7$ put $b_i=1500\cdot 2^{i-7}$. Induction gives $A_i>b_i^i$, since $A_{i+1}/A_i^2>i!/(i+1)>1$ and $b_i^{i-1}\ge 4^{i-1}\ge 2^{i+1}$. Thus $J_i>b_i$ and $1/J_i<2/b_i-2/b_{i+1}$. The cumulative loss $\sum_{i\ge7}1/J_i$ is therefore below $2/1500$ and the loss from rank six on is below $2/1500+1/48<0.023$. Missing indices contribute zero. Put
\[
 t=1-\sum_{i=5}^d 1/J_i,\qquad x=J_4.
\]
Then $t>0.977-1/7.5>0.843$, and a translate of $tQ_4$ is hollow by consecutive contractions. If $x\ge64$ then $J_5\ge x/2$ and one further contraction would give a hollow translate at scale greater than $0.977-3/64>0.93$ in rank three, impossible. Hence $x<64$.

Moreover
\[
 t>0.9986-Y/26000.\tag{9}
\]
Indeed $1/J_5\le Y/Y_5<Y/27000$. If $d\ge6$, then $Y_6\le J_6 J_5 Y\le 2J_6^2Y$, giving
\[
 1/J_6 < \sqrt{2Y/(14\cdot10^9)}
 < Y/702000 =Y(1/26000-1/27000).
\]
The second inequality follows from $2\cdot702000^2<75\cdot14\cdot10^9$ and $Y>75$. Add the losses above six, using $2/1500<0.0014$.

\subsection{Thirteen rational tests on the projected chord}

Table~\ref{tab:descent} gives three successive passes of the implication $t>m\implies Y<Z$. In the last pass $x<22$, since otherwise projection from $t>0.977$ yields a hollow translate at scale greater than $0.977-1/22>0.93$ in rank three. The initial two passes use $x<64$.

For $x$ below the first left endpoint $a$ in each pass, use $Y\le x^4\le a^4<Z$. For each interval $a\le x\le b$ the indicated $s$ satisfies $0.6<s\le m-1/a$, so a translate of $sQ_3$ is hollow by projection and contraction. Use (7) with $J_4\le b$ for rows marked R, and (7) with the replacement (8) for rows marked P. The given $B$ is a strict upper bound on $Y_3$, and $Y\le x Y_3<bB<Z$.

\begin{table}[!htbp]
\centering\small
\caption{Tests for $t>m\Rightarrow Y<Z$ on the intervals $a\le x\le b$. Column $B$ bounds $Y_3$ using (7) for R or (7) with (8) for P.}\label{tab:descent}
\vspace{3pt}
\begin{tabular}{ccccccc}\toprule
$m$ & $Z$ & $a$ & $b$ & $s$ & test & $B$ \\\midrule
0.843 & 1800 & 6.5 & 14 & 0.689 & R & 120 \\
0.843 & 1800 & 14 & 16 & 0.771 & R & 110 \\
0.843 & 1800 & 16 & 27 & 0.780 & P & 65 \\
0.843 & 1800 & 27 & 64 & 0.805 & P & 27 \\
0.929 & 555 & 4.8 & 8 & 0.720 & R & 63 \\
0.929 & 555 & 8 & 18 & 0.804 & P & 28 \\
0.929 & 555 & 18 & 42 & 0.873 & P & 11 \\
0.929 & 555 & 42 & 64 & 0.905 & P & 8.5 \\
0.977 & 220 & 3.85 & 5.2 & 0.717 & R & 41 \\
0.977 & 220 & 5.2 & 5.7 & 0.784 & R & 38 \\
0.977 & 220 & 5.7 & 7.1 & 0.801 & P & 30 \\
0.977 & 220 & 7.1 & 13 & 0.836 & P & 16 \\
0.977 & 220 & 13 & 22 & 0.900 & P & 9 \\
\bottomrule\end{tabular}
\end{table}

The bounds are finite rational substitutions. Check
\[
 729<128 s^3 B,\qquad 81<40s^2(s-0.6)B,
\]
then $162 b<40s^2 B$ in R or $gs>1$ and $81g^3<120(gs-1)B$ in P. No derivative or interpolation is needed here. Applying (9) successively gives
\[
\begin{aligned}
 Y<1800 &\implies t>0.9986-1800/26000>0.929,\\
 Y<555 &\implies t>0.9986-555/26000>0.977,\\
 Y<220 &\implies t>0.9986-220/26000>0.99 .
\end{aligned}
\]
Consequently a translate of $0.99Q_4$ is hollow. Its volume exceeds $0.99^4\cdot75>71$, contrary to the sole use of the four-dimensional input. This proves the claim.

\section{The marked projection}
\setcounter{equation}{9}
From now on suppose $P$ satisfies the hypotheses of Theorem~\ref{sharp} and $d!|P|\ge f_{d-1}^2$, with $d\ge2$. For a proper rank-$k$ image $Q$, $k\ge1$, mark a lattice point of its interior. Use lattice coordinates with that point at the origin. A lattice-surjective map splits in such coordinates. In fact, lift a basis of the image lattice and adjoin a basis of its kernel lattice. Their union is an integral basis by surjectivity. The corresponding change of variables preserves volume, and our translation lifts to an integral translation upstairs.

Write $G=f_k$ and $W=k!|Q|$. Call the mark eligible if either
\[
 W\le G\quad\text{or}\quad
 (k+1)!\int_Q h<G^2
 \quad\text{for every affine }h\ge0\text{ on }Q\text{ with }h(0)=1 .
\]
By Theorem~\ref{main} such a mark exists. Select an eligible mark of largest rank. Every higher proper image of $P$ has normalized volume strictly above its threshold since it contains an interior lattice point. In the next lemma we explain why either alternative supplies the same weak moment bound. This is what permits a step of the argument to keep a mark even if the new projected volume is too large for the first alternative.

\subsection{Affine moments at a lattice mark}

Let $Q\subset\R^k$ be a full-dimensional lattice polytope, $k\ge1$.
Translate an interior lattice point $\mathbf{a}$ to $0$ and write
\[
 W=k!|Q|,\qquad A(h)=(k+1)!\int_Q h(\mathbf{x})\,\mathrm{d}\mathbf{x} .
\]
A normalized height is an affine function nonnegative on $Q$ with $h(0)=1$.
We adapt the pyramid comparison of Liu, Tang, Tao and Zhang
(LTTZ, Lemma~2.3). We keep the zeros of an initial height while selecting a
facet. This lets us compare the selected height at different lattice marks.

\begin{lemma}\label{affine-mark}
Every normalized height satisfies $A(h)\le W^2$. If equality holds, there
are lattice points $\mathbf{y},\mathbf{v}_1,\ldots,\mathbf{v}_k$ and a normalized height $b$ such that
\[
 Q=\conv\{\mathbf{y},\mathbf{v}_1,\ldots,\mathbf{v}_k\},\qquad
 |\det(\mathbf{v}_1,\ldots,\mathbf{v}_k)|=1,\qquad b(\mathbf{y})=W,\quad b(\mathbf{v}_i)=0 .
\]
Every interior lattice point $\mathbf{x}$ with $h(\mathbf{x})\le1$ satisfies $b(\mathbf{x})=1$.
\end{lemma}

\begin{proof}
Fix a finite lattice generating set $U$ of $Q$. Start with $b=h$.
If the generators where $b$ vanishes fail to span $\R^k$ linearly,
choose a nonzero linear form $m$ vanishing on them, with sign chosen so that
$\int_Q m\ge0$. Since $0$ is interior, $m$ is negative on some generator.
Replace $b$ by $b+t m$, where
\[
 t=\min_{\mathbf{p}\in U,\ m(\mathbf{p})<0}\frac{b(\mathbf{p})}{-m(\mathbf{p})}>0 .
\]
This preserves normalization and every existing zero on $U$, adds a new
zero and never decreases $A(b)$. After finitely many steps choose linearly
independent zeros $\mathbf{v}_1,\ldots,\mathbf{v}_k$ in $U$.

Let $H=\max_Q b=b(\mathbf{y})$ with $\mathbf{y}\in U$. The simplex
$T=\conv\{\mathbf{y},\mathbf{v}_1,\ldots,\mathbf{v}_k\}$ lies in $Q$. Its altitude above the facet
in $b=0$ is $H$ times the altitude of $0$. Hence
$k!|T|=H|\det(\mathbf{v}_1,\ldots,\mathbf{v}_k)|\ge H$, so $H\le W$.
Set $V(t)=|\{\mathbf{x}\in Q:b(\mathbf{x})\ge t\}|$. For $0<t\le H$ let
$g=(V(t)/|Q|)^{1/k}$. For $0<s\le1$ we have
\[
 |Q|(1-s+sg)^k\le V(st)
 \le |Q|-|T|\bigl[1-(1-st/H)^k\bigr].
\]
The first inequality follows by Brunn--Minkowski applied to $Q$ and its
cap at $t$. The second removes the part of $T$ below height $st$.
The two bounding polynomials agree at zero. Comparing their right
derivatives there gives $g\le1-t|T|/(H|Q|)\le1-t/W$. Thus
\[
 \int_Q h\le\int_Q b=\int_0^H V(t)\,\mathrm{d}t
 \le |Q|\int_0^W(1-t/W)^k\,\mathrm{d}t=\frac{|Q|W}{k+1}.
\]
Equality forces $H=W$, since otherwise the last integral includes a
strictly positive tail. Then $|T|=|Q|$ and the determinant has absolute
value one. A proper closed convex subset of a body misses an open ball
in the body, so $T=Q$.

At any interior lattice point $\mathbf{x}$, translation and rescaling give
$A(p)\le W^2p(\mathbf{x})$ for every nonnegative affine $p$ on $Q$. Indeed, if
$p(\mathbf{x})=0$ then $p$ vanishes identically. At equality for $h$, we also have
$A(b)=W^2$, so $b(\mathbf{x})\ge1$. Since $b$ vanishes on all generators where
$h$ vanishes, there is $0<\varepsilon<1$ with $h-\varepsilon b\ge0$ on
$U$ and hence on $Q$. Applying the translated estimate to this difference
gives $1-\varepsilon\le h(\mathbf{x})-\varepsilon b(\mathbf{x})$. When $h(\mathbf{x})\le1$ this
forces $b(\mathbf{x})=1$.
\end{proof}

\begin{lemma}\label{marked-lift}
Suppose $A(h)\le G^2$ for every normalized height, where $G=f_k$.
Put $D=\max(G,W)$. For a body $K\subset\R^k\times\R^r$ projecting onto
$Q$, write $C=\{\mathbf{z}:(0,\mathbf{z})\in K\}$. Let $L$ be a lattice projection of
the fibre coordinates onto $\R^j$, $1\le j\le r$, and put
$B=\{(\mathbf{x},L\mathbf{z}):(\mathbf{x},\mathbf{z})\in K\}$. Then
\begin{equation}\label{lift-by-moment}
 (k+j)!|B|D^{j-1}\le j!|LC|G^{2j}.
\end{equation}
\end{lemma}

\begin{proof}
First we give the integer moment form of Berwald's inequality needed here.
For a normalized height $h$ put $M=A(h)/W>0$, $w=h/M$ and
$V(t)=|\{\mathbf{x}\in Q:w(\mathbf{x})\ge t\}|/|Q|$ for $t\ge0$. Then
$\int_0^\infty V(t)\,\mathrm{d}t=1/(k+1)$. Up to $H=\max_Q w$, the function
$V^{1/k}$ is concave by Brunn--Minkowski and starts at one. Thus
$V(t)\ge(1-t/H)^k$ on $[0,H]$, giving $H\le1$ by integration.
On $[0,1]$ the difference $V(t)-(1-t)^k$ is nonnegative before some
$c$ and nonpositive after it. Indeed, on $[0,H]$ the superlevel set
$V(t)^{1/k}-(1-t)\ge0$ is an interval containing zero, and $V=0$ above
$H$. The difference integrates to zero. Multiplying it by
$j(t^{j-1}-c^{j-1})$ and integrating therefore yields
\[
 \frac{1}{|Q|}\int_Q w^j
 =\int_0^1 jt^{j-1}V(t)\,\mathrm{d}t
 \le\int_0^1 jt^{j-1}(1-t)^k\,\mathrm{d}t
 =\frac{j!k!}{(k+j)!},
\]
where the last step follows by integration by parts.

Write $B_{\mathbf{x}}=\{\mathbf{z}:(\mathbf{x},\mathbf{z})\in B\}$. The section $B_0=LC$ has positive volume.
Indeed, take a ball in $B$ with centre projecting to $\mathbf{x}$. For some
$s>0$ we have $-s\mathbf{x}\in Q$. Combining the ball with a point over $-s\mathbf{x}$,
with weights $s/(1+s)$ and $1/(1+s)$, gives a ball in $B$ with centre
over zero. Brunn--Minkowski makes
$\rho(\mathbf{x})=|B_{\mathbf{x}}|^{1/j}$ concave. This function is upper semicontinuous,
since compactness places nearby fibres inside any open neighbourhood of
$B_{\mathbf{x}}$, and volume is outer regular. Its hypograph admits a supporting
hyperplane at $(0,\rho(0))$. The plane is nonvertical because $0\in\intr Q$.
Dividing the resulting upper affine support by $\rho(0)$ gives a normalized
height $h$ with $|B_{\mathbf{x}}|\le |LC|h(\mathbf{x})^j$. Fubini and the moment bound give
\[
 (k+j)!|B|\le j!|LC|\,A(h)\left(\frac{A(h)}W\right)^{j-1}.
\]
By Lemma~\ref{affine-mark} and the hypothesis,
$A(h)\le\min(W^2,G^2)$, whence $A(h)D\le WG^2$. This proves
\eqref{lift-by-moment}.
\end{proof}

In the terminal case $r=1$, suppose the fibre length $h$ is affine,
$h(0)=1$, $W=G$ and $(k+1)!|K|=G^2$. Then $A(h)=W^2$ by Fubini.
For any $\mathbf{x}\in\intr Q$ the same ball argument gives an interior point of
$K$ over $\mathbf{x}$. Joining it to either endpoint of that fibre puts the open
fibre in $\intr K$. If $K$ is hollow and $\mathbf{x}$ is integral, this forces
$h(\mathbf{x})\le1$ because every longer open interval contains an integer.
Lemma~\ref{affine-mark}
gives $b(\mathbf{x})=1$ at all these points. In fact $0$ is the only one.
In the simplex of the lemma, every such $\mathbf{x}$ has coefficient $1/W$ at
$\mathbf{y}$. Subtract its barycentric expression from that of $0$. The remaining
coefficient differences are integers because the $\mathbf{v}_i$ form a lattice
basis, and each has absolute value less than one. They all vanish.

\subsection{Excluding wide central sections}

Let $Q$ be the marked base of rank $k$, and let $C$ be the central fibre of
dimension $r\ge2$. It is a hollow body. The ball argument supplies an ambient interior point over zero. Any other fibre-interior point lies strictly between it and a further point in the fibre, hence is ambient interior too. The mark is integral. Put $G=f_k$, $W=k!|Q|$, $D=\max(G,W)$ and write
$F_0(G)=G$, $F_{j+1}(G)=F_j(G)(F_j(G)+1)$, so $F_j(G)=f_{k+j}$.
For a rank-$j$ lattice projection $u$ in the fibre coordinates, put $B=uC$
and let $T_u$ be the image retaining the base coordinates and applying $u$
to the fibre coordinates. The marked volume estimate gives
\[
 (k+j)!\,|T_u|\le H_j(B),\qquad
 H_j(B)=\frac{j!\,G^{2j}}{D^{j-1}}|B|.
\]
The constant height gives $(k+1)W\le G^2$. Thus $D=2$ for $k=1$,
and $6\le G\le D\le G^2/3$ for $k\ge2$.

\begin{lemma}\label{wide-central}
Suppose $\lw(C)\ge 1+2/D$. For every image $B$ of rank $2\le j<r$ assume
\[
 H_j(B)\ge
 \begin{cases}
 F_j(2) & k=1,\\
 F_{j-1}(G)^2 & k\ge2.
 \end{cases}
\]
Then $H_r(C)<F_{r-1}(G)^2$.
\end{lemma}

\begin{proof}
Suppose instead that $H_r(C)\ge F_{r-1}(G)^2$. Starting with $C_r=C$,
project successively along longest lattice chords to obtain $C_j$ down
to rank two. Write $V_j=|C_j|$, $J_j=L(C_j)$ and let $\mu_j$ be the
largest scale at which $C_j$ has a hollow translate after scaling.
This maximum exists since the scale is bounded by an inscribed ball,
translations can be taken modulo the lattice, and an interior lattice
point persists under small changes of scale and translation. Every
smaller positive scale also works. The chord estimates above give
\[
 V_j\le J_j^j,\qquad V_j\le J_jV_{j-1},\qquad
 J_{j-1}\le2J_j,\qquad \mu_{j-1}\ge\mu_j-1/J_j .
\]
Indeed, at scale $a$ with $aJ_j>1$, the unit chord level contains a
translate of $(a-1/J_j)C_{j-1}$. We start with $\mu_r\ge1$.
Widths are inherited since primitive forms pull back to primitive forms.

\paragraph{A base of rank one.}
Here $H_j(C_j)=j!\,2^{j+1}V_j$. If $r=2$, we get
$V_2\ge36/16>2=\Phi(2)$, impossible. For $r\ge3$ we have
$V_2\ge42/16=21/8$ and $V_3\ge42^2/96>18$.
At $b=\min(1,\mu_2)$ the planar estimate gives
$b^2V_2\le\Phi(2b)$ if $b>1/2$, whence $b\le37/42$ in all cases.
Thus $\mu_2\le37/42$.

Suppose $0.9\le a\le\min(1,\mu_3)$. A hollow translate of $aC_3$
has longest chord $\ell=aJ_3$ satisfying
\[
 3a\le\ell\le aU(a),\qquad U(a)=1/(a-37/42).
\]
The upper bound follows from the loss of scale. If $\ell<3a$, (3) at
$T=3a$ gives $2V_3\le27$. Since $\ell\ge2.7$, (1)--(2) bound
$a^3V_3$ by $\ell$ times the area of its unit chord level.
That hollow level has width at least $v=2a(1-1/\ell)\in(1,2]$.
Using $\Phi(v)$ and simplifying gives
\[
 a\big((2a-1)\ell-2a\big)V_3\le2(\ell-1)^2 .
\]
It follows that $V_3<M$ whenever the concave quadratic
$E(x)=a((2a-1)x-2a)M-2(x-1)^2$ is positive at both endpoints.
Table~\ref{tab:three} gives the resulting bounds by direct substitution.
\begin{table}[!htbp]
\centering\small
\caption{Bounds for the three-dimensional section. The last two columns give strict lower bounds for the endpoint values of $E$.}\label{tab:three}
\vspace{3pt}
\begin{tabular}{ccccc}\toprule
$a$ & $U(a)$ & $M$ & $E(3a)$ & $E(aU(a))$\\\midrule
$1$ & $42/5$ & $18$ & $9$ & $5$\\
$0.9$ & $105/2$ & $133$ & $37$ & $31$\\
$0.966$ & $10500/893$ & $26$ & $12$ & $2$\\
$0.992$ & $5250/583$ & $75/4$ & $9$ & $0.7$\\
\bottomrule\end{tabular}
\end{table}
The first row excludes $r=3$. For $r\ge4$ we show how the remaining
rows successively improve the scale available in rank three.

At every rank present, $j!\,2^{j+1}V_j\ge F_{j-1}(2)^2$.
In particular $V_4>4200$, $V_5>1\,380\,000\,000$ when present,
and $J_j\ge b_j=3000\cdot2^{j-6}$ for $j\ge6$.
Indeed $j!\,2^{j+1}b_j^j\le F_{j-1}(2)^2$ holds directly at six,
and the left side grows by at most squaring while the right side
grows by more than squaring. Here and below we use $(j+1)!\le(j!)^2$
and $(2x)^{j+1}\le x^{2j}$ for $j\ge3$, $x\ge4$.
Hence the loss above rank five is below $2/3000$.
Also $J_5>65$ when present, so $\mu_4\ge1-2/3000-1/65>14/15$.

We adapt the fourteen-copy test at scale fifteen from LTTZ, Section~4, to prove $J_4>15$. Otherwise take an open translate $A$ of
$(\intr C_4)/15$ such that $14A$ misses the lattice. The reduction of
$A$ modulo $\Z^4$ is injective by the chord bound. For prime $p$ let
$S$ consist of the residues of $p\mathbf{x}$ modulo $p$ for
$\mathbf{x}\in A\cap p^{-1}\Z^4$. Then $|S|/p^4\to |A|$ by Riemann sums.
No sum of fourteen members of $S$ is zero, by convexity.
For every $\mathbf{v}\in\mathbb F_p^4$, the slice
$R_{\mathbf{v}}=\{t\in\mathbb F_p\mid t\mathbf{v}\in S\}$ therefore satisfies
$14|R_{\mathbf{v}}|\le p+12$ by repeated sumset growth.

For completeness, nonempty $U,V\subset\mathbb F_p$ with $U+V$ proper
satisfy $|U+V|\ge|U|+|V|-1$. Induct on $|V|$, the singleton case
being immediate. Choose distinct $y,z\in V$ and $a\in U$ with
$a+z-y\notin U$, possible since $z-y$ generates the group. For
$t=a-y$, replace $U,V$ by $U\cup(t+V),V\cap(U-t)$.
The sumset can only shrink, the sum of the cardinalities is preserved,
and the second set contains $y$ but loses $z$. This proves the claim.
Summing the slice bound over $\mathbf{v}$ gives
$14(p-1)|S|\le p^4(p+12)$, since each nonzero scalar permutes the
vectors. Passing to the limit yields $14V_4\le15^4$, contradicting
$V_4>4200$.

Consequently $\mu_3\ge1-2/3000-1/65-1/15>0.9$, giving $V_3<133$.
If $V_3<u$ and $2uy^2\le1\,380\,000\,000$ with $y>0$, then
$V_4\le J_4 V_3$ gives $1/J_4<u/4200$, and when rank five is present
$V_5\le J_5J_4V_3<2J_5^2u$ gives $J_5>y$. Hence
\[
 \mu_3\ge1-2/3000-1/y-u/4200 .
\]
Taking $(u,y)=(133,2250)$ gives $\mu_3>0.966$ and $V_3<26$.
Taking $(26,5000)$ gives $\mu_3>0.992$ and $V_3<75/4$.
This contradicts the proper image bound $V_3\ge1806/96$.

\paragraph{A base of rank at least two.}
Now $w=1+2/D\le4/3$. At each rank present we have
\[
 F_{j-1}(G)^2D^{j-1}\le j!\,V_j G^{2j}.
\]
In particular $2DV_2\ge(D+1)^2$ since $D\ge G$. For $r=2$,
$V_2\le\Phi(w)=(D+2)^2/(4D)$ contradicts this since $D^2>2$.
For $r\ge3$ we obtain
\[
 V_3\ge11D^2,\qquad 2V_3\ge D^3 .
\]
Indeed $F_2(G)/G^3\ge(G+1)^2/G\ge49/6$ with $(49/6)^2>66$,
and $F_2(G)\ge G^4$ with $G^2\ge3D$.

We next bound $J_4\ge(17/2)D$ and $J_j\ge b_jD$ for
$b_j=400\cdot2^{j-5}$, $j\ge5$, whenever present.
For $b_4=17/2$ it suffices, as for every later rank, to verify
$D\,j!\,(G^2 b_j)^j\le F_{j-1}(G)^2$. At four this follows from
$D\le G^2/3$, $F_3(G)\ge G^8$ and $G^6\ge8(17/2)^4$.
From rank five on replace $D$ on the left by $G^2$.
The initial check is $G^{20}\ge120\cdot400^5$ since $F_4(G)\ge G^{16}$,
and the same squaring argument applies. The loss to rank three is
at most $(2/17+2/400)/D<1/(8D)$.

Set $L=J_3$, $s=1-1/(8D)-1/L$ and $\delta=D(ws-1)$.
Since $L^3\ge V_3\ge D^3/2$, we have $L>0.79D$. Thus
\[
 \delta L=\left(\frac{15}{8}-\frac{1}{4D}\right)L-(D+2)
 \ge\frac{11}{6}L-\frac43D>\frac18L .
\]
In particular $s>0$ and $1<ws\le2$. The last contraction supplies a
hollow translate of $sC_2$, so $s^2V_2\le\Phi(ws)$. Hence
\[
 2\delta V_2\le w^2D\le16D/9,\qquad
 \delta\le\frac{(D+2)^2}{(D+1)^2}\le\frac{64}{49},
\]
where the second bound uses $2DV_2\ge(D+1)^2$.
The lower bound on $\delta L$ now gives $L\le3D$.
If $L\le3D/2$, then $\delta>1/8$ gives $V_2\le64D/9$ and
$V_3\le LV_2\le32D^2/3$. If $L\ge3D/2$, then $\delta\ge1/2$ gives
$V_2\le16D/9$ and $V_3\le16D^2/3$. Both contradict $V_3\ge11D^2$.
\end{proof}

The two estimates are formalized in \texttt{Hollow.Half.obstruction}
and \texttt{Hollow.HighCheck.wide}. If every proper extension of the
marked base has normalized volume at least $F_j(G)$, the hypotheses
on $B$ follow from the marked volume estimate and
$F_j(G)>F_{j-1}(G)^2$. Taking $u$ to be the identity gives
$H_r(C)\ge (k+r)!\,|P|\ge F_{r-1}(G)^2$. Thus some primitive
integral form has width strictly less than $1+2/D$ on $C$.

\subsection{Raising the rank}
Suppose $r=d-k\ge2$. By Lemma~\ref{wide-central} and maximality of the rank there is a primitive integral form $\lambda$ whose interval on $C$ has length less than $1+2/D$. It also has length strictly greater than $1+1/G$. Indeed the rank-$(k+1)$ image retaining this form has normalized volume greater than $G(G+1)$, whereas \eqref{lift-by-moment} bounds it by $|\lambda C|G^2$.

Each endpoint of $\lambda C$ has denominator at most $W$. We use the determinant argument in LTTZ, Lemma~2.4, pp.~7--8. Take a finite lattice generating set $(\mathbf{q}_i,\mathbf{w}_i)$ of the entire polytope in the split coordinates and put $t_i=\lambda(\mathbf{w}_i)$. Keep every pair $(\mathbf{q}_i,t_i)$, including those with repeated base coordinate $\mathbf{q}_i$. A single lift per vertex of $Q$ need not give both extrema. A maximizing barycentric expression above zero with fewest positive coefficients uses linearly independent columns $(\mathbf{q}_i,1)$. Otherwise a dependence would allow perturbations in both signs. Optimality forces unchanged value along the dependence, so a coefficient can be made zero. Complete to a basis of columns with zero extra coefficients. Cramer's rule bounds the denominator by the absolute determinant, the normalized volume of a simplex in $Q$. The same argument applies to the minimum.

Consequently two distinct interior integers require length at least $1+2/W$. There is exactly one interior integer $z$. Reversing the form if necessary, we have
\[
 \lambda C=[z-p,z+q],\qquad 1/G<p\le q\le1 .
\]
Here the upper bounds come from uniqueness of the integer, and the strict lower bound comes from the total length. The point $(0,z)$ is interior to the new image $T$ by the open-fibre argument above.

For any affine $h\ge0$ on $T$ with $h(0,z)=1$, use the auxiliary convex body
\[
 \{(\mathbf{x},t,s):(\mathbf{x},t)\in T,\ 0\le s\le h(\mathbf{x},t)\}.
\]
It has interior since $h$ is positive at an interior point. Its projection onto the original base is $Q$ because $h\ge0$. Thus the original marked moment bound is still available. Apply \eqref{lift-by-moment} to the identity on its two fibre coordinates. The slope of $h(0,t)$ is at most $1/p$ by its left endpoint value. Since $q\ge p$,
\[
 (k+2)!\int_T h
 \le \frac{G^4}{D}\,2\int_{z-p}^{z+q} h(0,t)\,\mathrm{d}t
 \le \frac{G^4}{D}\frac{(p+q)^2}{p}
 < G^2(G+1)^2 .
\]
Indeed $(1+p)^2/p$ decreases strictly up to $p=1$, and $D\ge G$. This makes $(0,z)$ eligible, now in a proper image since $r\ge2$. Undoing the integral translation gives an eligible mark for a linear image of the original polytope and contradicts maximal rank. Thus $r=1$.

\section{Rigidity at the last projection}
In the remaining case let $K$ denote $P$ in the chosen coordinates. Its central fibre is an interval of length at most one. By \eqref{lift-by-moment}, $(k+1)!|K|\le G^2$, proving the asserted bound. Equality is now forced.

\paragraph{Affine endpoints.}
The upper endpoint of each fibre is concave on $Q$ and the lower endpoint is convex. Take affine supports $u$ above and $l$ below at the mark, and put $h=u-l$. The central length $h(0)>0$ is at most one. Hence
\[
 G^2=(k+1)!|K|\le A(h)\le h(0)G^2\le G^2 .
\]
The interval over zero has length one and no integer in its relative interior, so its endpoints are consecutive integers, and $h$ is normalized. The strict eligibility alternative fails, giving $W\le G$. Lemma~\ref{affine-mark} gives $W=G$. The actual length equals $h$ everywhere. Otherwise its upper semicontinuity gives a strict integral loss on a relatively open set of positive volume. Since each original interval is contained in $[l,u]$, the two endpoints agree with their affine supports throughout $Q$.

\paragraph{A simplex with one interior point.}
Lemma~\ref{affine-mark} gives $Q=\conv\{\mathbf{y},\mathbf{v}_1,\ldots,\mathbf{v}_k\}$ with the $\mathbf{v}_i$ an integral basis. As shown after Lemma~\ref{marked-lift}, $0$ is its only interior lattice point. The endpoints over the vertices are integral since they are vertices upstairs. Indeed, a convex decomposition of an endpoint projects to a decomposition of a vertex and therefore stays in that same fibre. Their values at zero are integral too. Thus $l$ and $u$ are integral on the lattice. In the basis $\mathbf{v}_i$ the distinguished vertex is $\mathbf{y}=-\sum_i a_i \mathbf{v}_i$, with $a_i$ positive integers by interiority. Applying the affine function $b$ to the barycentric expression of zero gives
\[
 1+\sum_i a_i=G .
\]
Reorder the $a_i$ in decreasing order, allowing ties.

\paragraph{Recovering the weights.}
This is the equality case of Ambro's simplex theorem \cite[Theorem~4.7]{ambro} with $q=1$, since the smallest barycentric coordinate is $1/G$. We give the finite argument underlying the Lean proof. For $1\le j\le k$ put $D_j=G-\sum_{i\le j}a_i$. Consider integer words $\mathbf{x}=(x_1,\ldots,x_j)$ with $0\le x_i<a_i$. Put $m(\mathbf{x})=\lfloor\sum_i x_i/D_j\rfloor$. Record
\[
 \left(\sum_i x_i\bmod D_j,\quad
       (x_i+a_i m(\mathbf{x})\bmod G)_{i<j}\right).
\]
If two records coincide, order their words so $m=m(\mathbf{x})-m(\mathbf{x}')\le0$ and write $\Delta_i=x_i-x'_i$. Then $\sum_i\Delta_i=D_jm$, so $G$ divides $\Delta_i+a_i m$ even for $i=j$. Set $z_i=(\Delta_i+a_i m)/G$ for $i\le j$ and zero thereafter. These integers sum to $m$. The lattice point $\sum z_i \mathbf{v}_i$ has barycentric coordinates
\[
 \frac{1-m}{G},\qquad z_i+\frac{a_i(1-m)}G\quad(1\le i\le k).
\]
All are positive, since for $i\le j$ the latter expression is $(\Delta_i+a_i)/G$. Uniqueness forces $\mathbf{z}=0$, giving $m=0$ and $\mathbf{x}=\mathbf{x}'$. Counting gives $\prod_{i\le j}a_i\le D_j G^{j-1}$.

Write $\beta_i=a_i/G$, $P_j=\prod_{i\le j}\beta_i$ and $r_j=1-\sum_{i\le j}\beta_i$. We just proved $P_j\le r_j$. With $R_j=1/f_j$ and $c_j=1/s_j$ one has $R_j=R_{j-1}-c_j=R_{j-1}c_j$. We claim
\[
 \log(R_j/P_j)\le (r_j-R_j)/\beta_j,\qquad r_j\ge R_j .
\]
Start at zero with $P_0=r_0=R_0=1$. At each step use $\beta_j\le\beta_{j-1}$ in the preceding nonnegative upper bound (zero at the first step) and add $\log(c_j/\beta_j)\le(c_j-\beta_j)/\beta_j$. A negative new gap would imply $P_j>R_j>r_j$. Any unequal entry makes the logarithmic inequality strict from that step onward. This is impossible at $j=k$, where $r_k=1/G=R_k$. Consequently $a_i=G/s_i$.

\paragraph{Returning to the original lattice.}
The affine map taking $0$ to $\mathbf{y}$ and $s_i \mathbf{e}_i$ to $\mathbf{v}_i$ is unimodular. Indeed, in contact coordinates its $i$th column is $(\mathbf{e}_i+\mathbf{a})/s_i$, where $\mathbf{a}=(a_1,\ldots,a_k)$. The $s_i$ are pairwise coprime with product $G$. Hence $s_i$ divides $a_j$ for $j\ne i$, and divides $1+a_i$ by the sum identity. The determinant is $(1+\sum_i a_i)/\prod_i s_i=1$ by the rank-one determinant formula.

By the affine mean formula on a simplex and the barycentric expression at zero,
\[
 G=h(\mathbf{y})+\sum_i h(\mathbf{v}_i)=h(\mathbf{y})+\sum_i a_i h(\mathbf{v}_i).
\]
Indeed the uniform mean of each barycentric coordinate is $1/(k+1)$ by permutation symmetry, and $A(h)=G^2$. For $k\ge2$ all $a_i>1$. Nonnegativity gives $h(\mathbf{v}_i)=0$ for each $i$, hence $h(\mathbf{y})=G$. In the remaining case $k=1$ the two integral heights sum to two. If both were one, the primitive integral linear form $t-l(\mathbf{x})+l(0)$ would have image $[l(0),l(0)+1]$, contradicting the proper projection property. Interchange the ends if needed to make the height at $\mathbf{y}$ two.

After the integral shear and translation subtracting $l(\mathbf{x})$ from the last coordinate, the interval over $\mathbf{x}$ is $[0,h(\mathbf{x})]$. The preceding base map, with last coordinate unchanged, takes $S_{d,0}$ onto this body. Indeed the lower face is the base simplex at height zero and the only other vertex is $(\mathbf{y},G)$. This proves Theorem~\ref{sharp}.

\section{A sharp threshold for hollow projections}
Nill and Ziegler \cite[Theorem~1.2]{nz} showed that in every fixed dimension there are only finitely many classes of hollow lattice polytopes with no hollow lattice projection of codimension one. Theorem~\ref{sharp} determines the largest volume among those exceptions.

\begin{corollary}\label{threshold}
Let $P$ be a full-dimensional hollow lattice polytope in $\R^d$, $d\ge2$. If
$d!|P|\ge (s_d-1)^2$, then either $P$ has a hollow lattice projection of rank $d-1$ or equality holds and $P$ is affinely lattice equivalent to $S_{d,0}$. The two alternatives are disjoint.
\end{corollary}
\begin{proof}
If $P$ admits no such projection, it lies in a maximal hollow lattice polytope $M$ by Nill and Ziegler \cite[Corollary~1.3]{nz}. Thus
\[
(s_d-1)^2\le d!|P|\le d!|M|\le (s_d-1)^2 .
\]
A proper inclusion would give strict inequality since $P$ is closed and the interior of $M$ is dense in $M$. Hence $P=M$, and Theorem~\ref{sharp} identifies it. Conversely, a maximal polytope admits no proper hollow lattice image by the kernel segment argument of Section~2.
\end{proof}

In dimension four the threshold is $42^2=1764$. For hollow four-simplices, Iglesias-Vali\~no and Santos \cite[Theorem~7.1 and subsequent discussion]{is} used $5184$ as an upper bound for a proposed search in the nonprojecting case. After setting aside $S_{4,0}$, it now suffices to search through normalized volume $1763$. The stronger condition of emptiness excludes even nonvertex boundary lattice points. This comparison concerns hollow simplices.

There is also a consequence for integer optimization. The reverse Chv\'atal--Gomory rank of an integral polytope is the supremum of the Chv\'atal--Gomory ranks of rational polyhedra having that integer hull.

\begin{corollary}\label{reverse}
Among full-dimensional hollow lattice polytopes in $\R^d$ of finite reverse Chv\'atal--Gomory rank, $d\ge2$, the largest ordinary volume is $(s_d-1)^2/d!$. The sole maximizing class is that of $S_{d,0}$.
\end{corollary}
\begin{proof}
By Conforti et al.\ \cite[Theorem~1]{cg}, for a full-dimensional lattice polytope $P$ the rank is infinite precisely when $P+\R \mathbf{v}$ has no interior lattice point for some nonzero $\mathbf{v}\in\Z^d$. Indeed $P$ is bounded, so its recession cone is trivial. Complete a primitive generator on this line to a lattice basis. In these coordinates the cylinder is $\pi(P)\times\R$ for the projection along the last coordinate. It contains no interior lattice point exactly when $\pi(P)$ is hollow. Conversely every rank-$(d-1)$ lattice projection splits this way. Apply Corollary~\ref{threshold} and attainment in Theorem~\ref{sharp}.
\end{proof}

This gives the optimal volume constant for the class in \cite[Lemma~18]{cg}. It gives no estimate of the rank itself.

\section{Scope of the formal proof}\label{scope}
The original formalization uses Lean 4.28.0 and the corresponding release of Mathlib.
The endpoint \texttt{Hollow.averkov\_conjecture\_eight} is quantified over $k\ge0$ in dimension $k+1$. Its statement includes lattice maximality and exact normalized volume of the example, the bound for every member of this class, and an affine equivalence carrying the whole lattice onto itself and the example onto any maximizer. The Lean coordinates place the long axis first. The separately accessible endpoints \texttt{Hollow.averkov\_maximum} and \texttt{Hollow.Marked.classify} isolate the maximum and the classification in dimension at least two, respectively.

The proof uses \texttt{Hollow.averkov\_reduction} for the small projection, \texttt{Hollow.Marked.advance} for the increase in rank, and \texttt{Hollow.Marked.terminal\_pivot} for the final simplex. The needed geometric estimates are proved in Lean. No theorem of Liu and coauthors is assumed as an axiom. This work does not formalize their positive-count theorem in its entirety. The formal argument and this exposition differ in some intermediate steps. For example, the code uses finite prime grids for the torus bound and a convex inclusion in the final identification.

The companion statement \texttt{AverkovLiteral.conjecture\_eight} uses ordinary volume and the convex hull of the displayed vertices. For Corollary~\ref{threshold}, \texttt{Hollow.sharp\_projection} gives a direct proof. In the bound one needs maximality only to ensure every proper image contains an interior lattice point. A proper hollow image factors through a hollow image of rank $d-1$, by first quotienting by one primitive direction in the kernel. Thus the bound applies equally to an exception and every hollow lattice polytope containing it. At equality this forces maximality. The interpretation via reverse rank in Corollary~\ref{reverse} uses the external characterization of Conforti et al.\ and is outside the formalization.

Lean checks formal statements. The prose argument and the comparison with earlier work require separate mathematical review.

Theorem and lemma numbers in citations refer to the linked preprint versions.

\clearpage
\section*{Statements and Declarations}
\paragraph{Funding.} The author received no funding for this work.
\paragraph{Competing interests.} The author declares no competing interests.
\paragraph{Author contributions and use of AI.}
Michael Reale directed the research and maintains the Lean formalization at Graviterra. He reviewed the main ideas, prior literature and relevance to the mathematical community. ChatGPT Astra carried out the mathematical search, developed the Lean proofs and drafted the manuscript. OpenAI Codex agents checked the arguments and references, edited the paper and prepared the verification materials. The formal checks cover the statements specified in Section~\ref{scope}. They do not evaluate the literature comparison or the interpretation of the results.
\paragraph{Data and code availability.}
The mathematical arguments use no empirical data. The Lean project is maintained separately from the manuscript by Graviterra.


\begin{thebibliography}{9}
\raggedright
\bibitem{ambro} Ambro, F. Variation of log canonical thresholds in linear systems. Int. Math. Res. Not. \textbf{2016}, 4418--4448 (2016). \url{https://doi.org/10.1093/imrn/rnv284}. \href{https://arxiv.org/abs/1411.2770}{Preprint}.
\bibitem{averkov} Averkov, G. Local optimality of Zaks--Perles--Wills simplices. Adv. Appl. Math. \textbf{112}, 101943 (2020). \url{https://doi.org/10.1016/j.aam.2019.101943}. \href{https://arxiv.org/abs/1803.04852}{Preprint}.
\bibitem{aw} Averkov, G., Wagner, C. Inequalities for the lattice width of lattice-free convex sets in the plane. Beitr. Algebra Geom. \textbf{53}, 1--23 (2012). \url{https://doi.org/10.1007/s13366-011-0028-8}. \href{https://arxiv.org/abs/1003.4365}{Preprint}.
\bibitem{aww} Averkov, G., Wagner, C., Weismantel, R. Maximal lattice-free polyhedra: finiteness and an explicit description in dimension three. Math. Oper. Res. \textbf{36}, 721--742 (2011). \url{https://doi.org/10.1287/moor.1110.0510}. \href{https://arxiv.org/abs/1010.1077}{Preprint}.
\bibitem{cg} Conforti, M., Del Pia, A., Di Summa, M., Faenza, Y., Grappe, R. Reverse Chv\'atal--Gomory rank. SIAM J. Discrete Math. \textbf{29}, 166--181 (2015). \url{https://doi.org/10.1137/140959882}. \href{https://arxiv.org/abs/1211.0388}{Preprint}.
\bibitem{is} Iglesias-Vali\~no, \'O., Santos, F. The complete classification of empty lattice $4$-simplices. Rev. Mat. Iberoam. \textbf{37}, 2399--2432 (2021). \url{https://doi.org/10.4171/RMI/1268}. \href{https://arxiv.org/abs/1908.08933}{Preprint}.
\bibitem{nz} Nill, B., Ziegler, G.~M. Projecting lattice polytopes without interior lattice points. Math. Oper. Res. \textbf{36}, 462--467 (2011). \url{https://doi.org/10.1287/moor.1110.0503}. \href{https://arxiv.org/abs/1101.4292}{Preprint}.
\end{thebibliography}
\end{document}